\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{newtxtext,newtxmath}
\usepackage[margin=30mm,top=28mm,bottom=28mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,titlesec}
\definecolor{ink}{HTML}{173347}
\definecolor{teal}{HTML}{006460}
\usepackage[unicode,colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Xan Morice-Atkinson},pdftitle={Eight affine rational points on y² − y = xⁿ − x for every n ≥ 15},
 pdfsubject={Rational points, height bounds and formal proofs in Lean}]{hyperref}
\usepackage{bookmark}
\titleformat{\section}{\Large\bfseries\color{ink}}{\thesection.}{.5em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{2.4ex}{1.3ex}
\titlespacing*{\subsection}{0pt}{2.2ex}{.9ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{{\small\ttfamily\detokenize{#1}}}

\newcommand{\files}[1]{\par\smallskip\noindent{\small\textsf{\color{teal}\bfseries Lean.}\enspace #1}\par}

\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Eight affine rational points}{start}
\begin{center}
{\fontsize{22pt}{26pt}\selectfont\bfseries\color{ink}
Eight affine rational points on\\[4pt]
\(y^2-y=x^n-x\) for every \(n\ge 15\)\par}
\vspace{4pt}
{\large Xan Morice-Atkinson\par}\vspace{3pt}
{\small\textbf{AI use.} GPT-6.3 Astra (OpenAI Codex) drafted this paper and checked formal statements.\par}
\end{center}
\vspace{1mm}
\begin{abstract}
\noindent For every integer \(n\ge15\), the only rational numbers \(x\)
for which \(4x^n-4x+1\) is a square in \(\Q\) are \(-1,0,1,1/4\).
Each gives two affine rational points on \(y^2-y=x^n-x\). For \(n\ge17\) two estimates for a quadratic pair bound the
height of a hypothetical fifth argument. At \(n=16\) we retain a common
divisor in a separate estimate for the larger signed factor. This permits
a simultaneous congruence test for the complementary factors of the
denominator. At \(n=15\) we instead use a rank bound and a congruence
modulo four in the space of \(2\)-adic logarithms. Lean proofs accompany
the arithmetic estimates, the finite checks and the residue disk argument.
\end{abstract}

\section{The four abscissae}\label{s:main}
The equation \(y(y-1)=x(x^{n-1}-1)\) pairs the ordinates by
\(y\mapsto1-y\). Completing the square explains why \(1/4\) works for every \(n\).
At \(x=1/4\) the last two terms cancel in
\((y-1/2)^2=x^n-x+1/4\), leaving \(4^{-n}\).

\begin{theorem}\label{thm}
For each integer \(n\ge15\), the complete set of affine rational points
of \(y^2-y=x^n-x\) is given below. Each row gives two distinct points.
\begin{center}
\normalfont\begin{tabular*}{.87\linewidth}{@{\extracolsep{\fill}}ccc@{}}
\toprule
Abscissa \(x\)&Ordinates for odd \(n\)&Ordinates for even \(n\)\\
\midrule
\(0\)&\(0,\ 1\)&\(0,\ 1\)\\
\(1\)&\(0,\ 1\)&\(0,\ 1\)\\
\(-1\)&\(0,\ 1\)&\(-1,\ 2\)\\
\(1/4\)&\(\tfrac12-2^{-n},\ \tfrac12+2^{-n}\)&\(\tfrac12-2^{-n},\ \tfrac12+2^{-n}\)\\
\bottomrule
\end{tabular*}
\end{center}
Thus there are eight affine rational points, of which six are integral.
\end{theorem}

This conclusion fails at smaller exponents. For instance
\(91^2-91=2^{13}-2\), so both \((2,91)\) and \((2,-90)\) lie on the
curve of exponent \(13\).
At exponent \(5\), Dogra's determination of the rational points
\cite[Theorem~1]{dogra} includes the extra abscissa \(-15/16\).
Stoll \cite[\S6]{stoll} records the pair over \(1/4\) and explains
a difficulty at \(15\) and \(19\) arising from a noninjective localization
map on the \(2\)-Selmer group. Our treatment of \(19\) uses heights.
At \(15\) the full integral lattice in the logarithm space supplies the
additional information.

Call a solution \emph{extra} if \(x\notin\{-1,0,1,1/4\}\).
Sections~\ref{s:pair}--\ref{s:grid} exclude extra solutions for \(n\ge17\).
Sections~\ref{s:split}--\ref{s:fan} treat \(16\), and
Sections~\ref{s:rank}--\ref{s:disk} treat \(15\). We state the more
extensive formal calculations as lemmas and identify their proof files.
No assertion about completeness at \(14\) is needed.

\newpage
\section{Two height estimates}\label{s:pair}
Write \(x=a/b\) and \(y=c/d\) in lowest terms, with \(b,d>0\).
Put \(H=\max(\abs a,b)\), \(h=\log H\), and \(C=\abs{b-4a}\).
For an extra solution, \(H\ge2\) and \(aC\ne0\). All logarithms are
natural. Terminating decimals in inequalities denote exact rationals.

\begin{lemma}\label{clear}
For \(n\ge2\) one has \(d^2=b^n\). With \(z=2c-d\),
\begin{equation}\label{square}
 z^2=4M+D,\qquad M=a^n,\qquad D=b^{n-1}(b-4a).
\end{equation}
In particular \(b\) is a square for odd \(n\).
\end{lemma}
\begin{proof}
The numerator \(c(c-d)\) is coprime to \(d\), and
\(a^n-ab^{n-1}\) is coprime to \(b\). Equating reduced denominators
and completing the square gives~\eqref{square}. The last assertion
follows by taking valuations at each prime.
\end{proof}

Let \(u,v\) be the roots of \(T^2-zT+M\). Then \(uv=M\) and
\((u-v)^2=D\). Thus the primes in \(a\) occur to high order in a
product, while those in \(b\) occur to high order in a squared difference.
The two choices \((u,u-v)\) and \((u,v)\), together with their conjugate
orderings, detect these contributions separately.

\begin{lemma}[Cyclic estimates]\label{cyclic}
For an extra solution with \(n\ge17\), put \(L=\max(9,nh/6+1.04)\).
Then
\begin{align}
 0.23445\,n\log\abs a-\tfrac{11}{12}\log C&\le L+3.59,\label{num}\\
 0.2303\,(n-1)\log b-\tfrac12\log C&\le L+3.59.\label{den}
\end{align}
\end{lemma}
\begin{proof}
We detail the specialization of the formal cyclic inequality
\cite{cyclic}. Put \(A=\abs a^n,\ B=b^{n-1}\). The integers \(A\)
and \(BC\) are coprime. Each positive prime valuation in \(A\) or \(B\)
is at least \(17\), since at \(17\) the orders in \(B\) are multiples of
\(32\). Also \(2\mid C\) exactly when \(2\mid B\), in which case
\(2\mid z\). These are the local hypotheses of \code{local_sum}
in \code{RationalSum.lean}.

Write \(\nu_p\) for the ordinary prime order. For the respective pairs,
the checked lower bounds for the average of the two local contributions
obtained by interchanging \(u\) and \(v\) are
\[
 \tfrac{0.4689}{2}\nu_p(A)-\tfrac{11}{12}\nu_p(C),\qquad
 \tfrac{0.4606}{2}\nu_p(B)-\tfrac12\nu_p(C).
\]
The factors of \(1/2\) have different origins. For the numerator
one averages the orders of the two roots, whose sum is \(\nu_p(A)\).
For the denominator one uses \(2\nu_p(u-v)=\nu_p(B)+\nu_p(C)\).
The local comparison includes \(p=2\), with the parity conditions above.
Summing with weights \(\log p\) gives the two left sides. The cyclic bound for the two signs of the square
roots of the ratios gives the upper bound \(L+3.59\), provided
\(L\ge9\) bounds \(\log(\abs X^{1/3}+\abs Y^{1/3})\) at each complex
embedding of each pair \((X,Y)\). Indeed \(z^2\le9H^n\) and
\(\abs D\le5H^n\). The parallelogram identity gives
\(\abs u^2+\abs v^2=(z^2+\abs D)/2\le7H^n\), so the logarithm is at most
\(nh/6+\log(2\cdot 8^{1/6})<nh/6+1.04\).
\end{proof}
\files{\code{SplitSource.lean} derives the cyclic input from the spectral theorem and
the local comparison. The local bounds are in \code{RationalPrime.lean} and
\code{RationalSum.lean}. The global step is \code{Six.bound} in \code{SixBound.lean}.
The assembled lemma is \code{point_estimate} in \code{RationalEstimate.lean}.}

\newpage
\section{From an infinite range to finite boxes}\label{s:bounds}
\begin{prop}\label{bounds}
For an extra solution at \(n\ge19\), the bounds in the following two
tables are strict.
\begin{center}
\normalfont\begin{tabular}{@{}r*{10}{c}@{}}
\toprule
\(n\)&19&20&21&22&23&24&25&26&27&28\\
\midrule
\(k\) with \(H<2^k\)&21&15&16&14&14&13&12&11&10&9\\
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}lrlrlr@{}}
\toprule
\(n\)&Bound on \(H\)&\quad \(n\)&Bound on \(H\)&\quad \(n\)&Bound on \(H\)\\
\midrule
\(29\)&\(1\,024\)&\quad \(39\)--\(43\)&\(64\)&\quad \(65\)--\(91\)&\(8\)\\
\(30\)--\(31\)&\(512\)&\quad \(44\)--\(51\)&\(32\)&\quad \(92\)--\(169\)&\(4\)\\
\(32\)--\(34\)&\(256\)&\quad \(52\)--\(64\)&\(16\)&\quad \(170\) and above&\(2\)\\
\(35\)--\(38\)&\(128\)&&&&\\
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\begin{proof}
Use \(C\le5H\), so \(\log C\le h+1.61\). In~\eqref{num} take
\(\abs a=H\), or in~\eqref{den} take \(b=H\), according to which
coordinate attains the maximum. For \(n\ge29\), both choices imply
\begin{equation}\label{large}
 (0.229n-0.76)h\le\max(9,nh/6+1.04)+5.77 .
\end{equation}
For example, the coefficient on the numerator side before weakening is
\(0.23445n-11/12\). Its excess over \(0.229n-0.76\) is positive
already at \(29\) and increases with \(n\).

For an interval beginning at \(r\), the claimed bound \(2^k\) follows
as soon as
\begin{align*}
 0.693k(0.229r-0.76)&>14.77,\\
 0.693k\big((0.229-1/6)r-0.76\big)&>6.81 .
\end{align*}
Indeed \(h\ge k\log2>0.693k\) would contradict either branch
of~\eqref{large}. Substitution of the ten pairs \((r,k)\) in the
second table proves all its entries. In particular \(H<2\) excludes
every \(n\ge170\) without a search.

For \(23\le n\le28\), keeping the numerator coefficient in both
cases gives \((0.23445n-11/12)h\le L+5.066\).
Here \(0.2303(n-1)-1/2\ge0.23445n-11/12\). The same two comparisons
give the last six entries of the first table.

For \(n=19,21,22\), split at \(b/H=r\), with \(r=0.7,0.8,0.805\),
respectively. Above the split use~\eqref{den} with \(\log b\ge h+\log r\).
Below it, \(\abs D\le 5r^{n-1}H^n\) improves the complex estimate for
\((u,u-v)\). In~\eqref{num} the constant \(1.04\) may then be replaced
by \(0.385,0.53,0.505\), respectively, and \(C\le(4+r)H\).
The numerical hypotheses and their implications are proved in
\code{TightHeight.lean} and \code{RatioHeight.lean}.

At \(20\), use~\eqref{den} when \(b=H\). When \(\abs a=H\), the
integer factors \(z\pm2a^{10}\) give the stronger bound
\[
 0.4645\cdot10h-\tfrac56\log C+\tfrac56\log2
 \le\max(9,10h/3+1.23)+2.90
\]
by \code{even_estimate} in \code{TwentyHeight.lean}. Both inequalities
contradict \(h\ge15\log2\).
\end{proof}
\files{The two tables use \code{GridResult.lean}, \code{MiddleHeight.lean},
\code{RationalHeight.lean} and \code{RationalCutoff.lean}.}

\newpage
\section{The last two height bounds and the square tests}\label{s:grid}
\begin{lemma}\label{low}
An extra solution at \(17\) has \(H<2^{22}\), and one at \(18\) has
\(H<327\,680\).
\end{lemma}
\begin{proof}
Suppose first that \(n=17\) and \(h\ge22\log2\). For \(b/H\ge0.85\),
the ratios \(u/v,v/u\) are reciprocal. Taking both square roots and
closing under inversion thus leaves at most four values. The resulting
cyclic estimate \cite{cyclic} improves the additive term in~\eqref{den}
to \(2.90\). Substituting \(\log b\ge h-0.163\) and \(\log C\le h+1.61\)
gives
\[
 (16\cdot0.2303-\tfrac12-\tfrac{17}6)h
 \le 3.94+16\cdot0.2303\cdot0.163+0.805 ,
\]
which contradicts \(h\ge22\cdot0.693\).

For \(b/H\le0.85\), the bound \(\abs D\le0.375H^{17}\) and
\(z^2=4a^{17}+D\) force \(a=H>0\). Put \(g=1\) for odd \(b\) and
\(g=4\) for even \(b\). Use the pair \((z\pm2\sqrt M)/g\).
Its product is \(D/g^2\) and its squared difference is \(16M/g^2\).
This places the high power of the numerator in the difference.
The local order \(17/2\) permits slope \(15/17\) in the estimate.
The formal calculation in \code{ConjugateSum.lean} and
\code{ConjugateArch.lean} gives
\[
 0.46189\cdot\tfrac{17}2h-\tfrac56\log C+\log2
 \le\tfrac{17}6h+c_0+2.90 .
\]
For \(b/H\le0.68\), take \(c_0=0.555\) and \(C\le4H\).
For \(0.68\le b/H\le0.85\), take \(c_0=0.72\) and \(C\le3.32H\).
Using \(\log4<1.387\) and \(\log3.32<1.201\), respectively,
again contradicts \(h\ge22\cdot0.693\).

At \(18\), use \(U=z+2a^9,\ V=z-2a^9\), with \(UV=D\) and
\(U-V=4a^9\). Suppose \(H\ge327\,680\), so \(h\ge12.699\).
Below \(b/H=0.73\), we have \(\abs a=H\), \(C\le4.73H\) and
\(27\abs D\le135(0.73)^{17}H^{18}\le H^{18}\).
The small-product estimate in \code{even_pair} gives
\[
 0.46292\cdot9h-\tfrac56\log C+\tfrac56\log 2
 \le3h+0.603+2.90 .
\]
With \(\log4.73<1.554\) this forces \(h<12.699\).
For \(b/H\ge0.73\), use both factors paired with their differences.
The second bound in \code{even_pair} gives
\[
 0.4645\,(17\log b-4\log 2)-\tfrac56\log C
 \le2(3h+1.23+2.90).
\]
Now \(\log b\ge h-0.315\) and \(\log C\le h+1.61\) give the same
contradiction. These calculations are in \code{EvenCut.lean}.
\end{proof}

\begin{prop}\label{grid}
There is no extra solution for any \(n\ge17\).
\end{prop}
\begin{proof}
It remains to check the strict boxes of Proposition~\ref{bounds} and
Lemma~\ref{low} up to \(169\). For fixed \(b\), reject a signed numerator
\(a\) if the right side of~\eqref{square} is a nonsquare modulo a test
prime. A square over \(\Z\) survives, even at primes dividing \(b\).
For survivors, test nonnegativity and equality with the square of the
integer square root. This test is exact because \(d^2=b^n\) and a root
gives \(y=(d+z)/(2d)\).

At odd exponents the rows need only square denominators. At \(17\) this
means \(b=j^2\) with \(1\le j\le2047\). At \(18\), allocating the powers
in \(b^{17}\) between \(U,V\) gives \(b=rs\) with \(r,s<1024\)
by \code{DenSplit.lean}. Their smaller member is at most \(572\)
since \(573^2>327\,680\). The verified row tests find no extra point.
\end{proof}
\files{\code{HeightSeventeen.lean} proves the bound at \(17\).
\code{SeventeenResult.lean} covers its 64 blocks.
\code{Eighteen.lean} joins 640 blocks of 512 rows.
\code{GridResult.lean} and \code{TwentyNine.lean} finish the other ranges.}

\newpage
\section{The larger signed factor at exponent 16}\label{s:split}
A rectangular search at \(16\) would discard the information in the two
integer factors of~\eqref{square}. We use the larger of these factors to
replace the numerator by a much smaller coefficient.

\begin{lemma}[Denominator split]\label{split}
An extra point at \(16\) gives coprime integers \(r,s\ge2\), with \(s\)
odd, \(b=rs\), and nonzero integers \(u,v\) such that \(uv=b-4a\).
Set \(g=4\) for even \(r\) and \(g=1\) otherwise. Then
\begin{equation}\label{uv}
 U=r^{15}u/g,\qquad V=gs^{15}v,\qquad
 UV=b^{15}(b-4a),\qquad U-V=4a^8 .
\end{equation}
Moreover \(U/g,V/g\) are integers and
\begin{gather*}
 16\,384\le b<6\,200\,000,\qquad H<11\,600\,000,\\
 r,s\le7152,\qquad 7b<10\abs a .
\end{gather*}
\end{lemma}
\begin{proof}
Start with \(z+2a^8,z-2a^8\). No odd prime of \(b\) divides their
difference, so its full contribution from \(b^{15}\) goes to one factor.
For even \(b\), the difference has order two at \(2\) and the product
has order at least \(15\). Thus one factor has order exactly two and the
other carries the remaining power. Changing \(z\) to \(-z\) if necessary
places the larger power on the first side. This gives~\eqref{uv}.
If all denominator primes go to one side, \(b^{15}\) divides \(4U\)
or \(4V\). The initial bound \(H<2^{32}\) in \code{EvenCut.lean}
and \(\max(\abs U,\abs V)\le5H^8\) give
\(b^{15}<20\cdot2^{256}\), hence \(b\le167\,615\).
The interval certificate used by \code{reject_whole} in
\code{SplitTest.lean} excludes precisely this possibility.

The lower bound on \(b\) comes from the modular exclusion in
\code{remaining16}. For the upper bounds put \(P=U/g,\ Q=V/g\).
The cyclic estimates on \((P,P-Q)\) and \((Q,Q-P)\) keep the terms
coming from the common divisors of \(P,Q\) with \(C\).
Adding them and using \(C\mid\gcd(\abs P,C)\gcd(\abs Q,C)\) gives
\[
 7.0245\log b\le\tfrac{37}6h+9.53 .
\]
For \(b/H<0.535\), the difference has magnitude \(4H^8\) and
\(\abs{UV}\le5(0.535)^{15}H^{16}\). Since the larger magnitude is
at least \(2H^8\), the smaller is at most \(0.06^3H^8\).
The separate estimate on the larger factor now gives
\(0.2464h\le4.006\). In the complementary range the displayed
inequality suffices. Together they yield \(h<16.26\) and
\(\log b<15.635\). The estimates with \(10\abs a\le7b\) contradict
\(b\ge16\,384\), giving the ratio assertion.
Finally \(\abs U,\abs V\le5H^8\) by~\eqref{square}. Thus
\(r^{15}\le5gH^8\) and \(gs^{15}\le5H^8\), giving the factor bounds.
\end{proof}
\files{These estimates are proved in \code{BlockGeometry.lean},
\code{BlockLarge.lean}, \code{BlockCut.lean}, \code{BlockRatio.lean}
and \code{BlockWindow.lean}.}

\subsection{Choosing the orientation}
If \(\abs U\ge\abs V\) then \(U>0\), since \(U>V\). Otherwise use
\((-V,-U)\), preserving product and difference. The first factor is now
\(F=\max(\abs U,\abs V)\), and its partner is \(F-4a^8\). Hence
\begin{equation}\label{octic}
 F^2+4ab^{15}=b^{16}+4Fa^8 .
\end{equation}
We have \(F\ge H^8\). Indeed \(4\abs a^8\le2F\), and \(7b<10\abs a\)
gives \(C\ge b\), whence \(F^2\ge b^{15}C\ge b^{16}\).
Write \((k,j)=(r,u)\) on the first side and \((s,-v)\) on the second.
In both cases \(j>0\), \(j\mid C\) and \(4F=mk^{15}j\) for
\(m\in\{1,4,16\}\).

\newpage
\section{A finite test for complementary factors}\label{s:fan}
\begin{lemma}\label{budget}
With the preceding notation, \(k^7j^6\le400\,000^6\).
\end{lemma}
\begin{proof}
Set \(E=\gcd(F/g,C)\). Since \(g^2\mid r^{15}\), equation~\eqref{uv}
shows that \(j\mid F/g\). Hence \(E\ge j\).
With \(F\) as the scale, the cyclic bound for the larger factor
(\code{scaled} in \code{FanScale.lean}) gives
\[
 0.4683\log F-\tfrac56\log C+
 (\tfrac56-0.4683)\log E
 \le\tfrac13\log F+0.816+2.895 .
\]
Here the smaller factor has magnitude at most \(F\) and the difference
at most \(2F\), giving \(\log(1+2^{1/3})<0.816\).
Using \(\log C\le(\log F)/8+1.61\) leaves the coefficient
\(0.0308\) on \(\log F\). Substitution of \(4F\ge k^{15}j\) gives
\[
 0.462\log k+\tfrac{19}{48}\log j
 \le 0.816+2.895+\tfrac56\cdot1.61+0.0308\log4
 <\tfrac{19}{48}\log400\,000 .
\]
Since \(0.462\ge(19/48)(7/6)\), exponentiation proves the claim.
The term involving \(E\) supplies most of the coefficient of \(\log j\).
\end{proof}

\begin{prop}\label{sixteen}
There is no extra solution at \(16\).
\end{prop}
\begin{proof}
Write \(b=k\ell\). The congruences in \code{SplitParity.lean} leave the
following cases. When \(r\) is even, \(u+r\equiv4\pmod8\) and
\(v+s\equiv0\pmod{32}\). The last row uses the sign in \(j=-v\).
\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Choice of \(F\)&\(m\)&Necessary conditions\\
\midrule
\(U\), \(r\) even&1&\(k\) even, \(j+k\equiv4\pmod8\)\\
Either, \(r\) odd&4&\(k,j\) odd\\
\(-V\), \(r\) even&16&\(k\) odd, \(j\equiv k\pmod{32}\)\\
\bottomrule
\end{tabular}
\end{center}
For each triple \((k,j,m)\), the integer \(w=mk^7j/4\) is fixed.
Now \(F=k^8w\) and \(\ell^8\le w\). Dividing~\eqref{octic} by
\(b^{16}\) gives \(t^2+4x=1+4tx^8\) with \(t=w/\ell^8\).
For a test prime \(p\ne2\), retain \(\ell\) whenever \(p\mid w\ell\).
Otherwise \(p\nmid k\) since \(k\mid4w\), and the residue of \(t\)
must admit at least one \(x\) in \(\F_p\). Intersecting the resulting
sets of bits for \(\ell\) preserves every solution.

For a surviving \(\ell\), check~\eqref{octic} in the integer \(a\).
The polynomial \(4Fa^8-4b^{15}a-(F^2-b^{16})\) is strictly convex.
Bisection on both branches detects every integer root with
\(\abs a<2^{32}\), enough by Lemma~\ref{split}. The checked batches
find no admissible root. Every \(k\le7152\) is \(i+512q\)
with \(0\le i<512,\ 0\le q<14\). For \(k\ge2\) each row checks
that its first omitted \(j\) violates Lemma~\ref{budget}. A row
can be discarded outright if all its \(F\) are below \(16\,384^8\).
This exhausts both orientations.

As a check on the size of the calculation, the three rows of the
parity table account respectively for \(35\,368,\ 142\,806,\ 8\,926\)
triples \((k,j,m)\) after the whole-row test. One triple can still
stand for many values of \(\ell\). The finite proof uses the verified
endpoints and tests, independently of these counts.
\end{proof}
\files{\code{FanPoint.lean} constructs the entry. \code{FanCover.lean} proves
coverage. \code{FanResult.lean} joins the 512 checks at endpoints
\(0,132,220,346,512\) and proves \code{no_extra_sixteen}.}
\newpage
\section{A rank bound and four logarithms at exponent 15}\label{s:rank}
Put \(f(X)=X^{15}-X\). The smooth projective model has genus seven
and a single point at infinity. We use the rank development distributed
with the exponent \(15\) proof. Its group \(G\) is generated by rational
divisors represented by polynomial graphs, with the degree removed at
infinity. The comparison with the Picard group supplies finite generation
\cite{geometry}. We give the two inputs from this calculation explicitly.

\begin{lemma}[Descent and integration]\label{log}
The rank of \(G\) is at most four. For the differentials
\(\omega_i=x^i\,dx/(1-2y)\), \(0\le i\le6\), the integrals of rational
point differences within the disks used below belong to a common subspace
\(W\subset\Q_2^7\) of dimension at most four. The lattice
\(\Lambda=W\cap\Z_2^7\) contains four vectors whose reductions are the rows
\begin{equation}\label{rows}
 \begin{pmatrix}
 0&0&0&0&0&0&1\\
 2&2&2&1&1&2&2\\
 1&2&3&1&0&2&3\\
 0&0&1&0&1&0&2
 \end{pmatrix}\pmod4 .
\end{equation}
\end{lemma}
\begin{proof}
Here are the intermediate results of the formal descent. Write
\(K=\Q(\alpha)\), where \(\alpha(\alpha^2-4)^7+2=0\), and set
\(\theta=(4-\alpha^2)^{-1}\). The polynomial for \(\alpha\) is
Eisenstein at \(2\), and \(f(\theta)+1/4=0\).
For a monic graph polynomial \(p\), the descent value is the class of
\((-1)^{\deg p}p(\theta)\) modulo squares in \(K^\times\).
The halving argument bounds the rank by the dimension of the span
\(V\) of these classes. They have even valuations at all finite primes.

The space \(S\) of square classes with these even valuations has
dimension at most ten. Indeed the signature is \((3,6)\), contributing
nine dimensions from units modulo squares. The certified ideal
calculation bounds \(\#\operatorname{Cl}(K)[2]\) by two. It proves that
prime ideals of norm at most \(400\) generate a subgroup of odd index
using a finite-order Hecke theorem \cite{hecke}, then bounds the order
of that subgroup by two.

At \(2\), choose a unit representative locally and reduce it to \(B\)
in \(\F_2[T]/(T^{15})\), with \(\alpha\) mapping to \(T\).
The coefficients of degrees \(11,12,10,13,7\) in \(B'/B\bmod T^{14}\)
vanish on \(V\). On four units and a generator of the square of an
ideal, their matrix has rank five. One can check this by encoding
\(\sum b_iT^i\) as \(\sum b_i2^i\). The five reductions are
\(16201,17341,2817,23093,6583\). The class of \(-1\) also passes
these tests but fails the real sign condition on \(V\) at the negative
root \(\theta\). Consequently \(\dim V\le10-5-1=4\).

Solve \(B(B'/B)=B'\) successively from degree zero upwards.
With one row per reduction and the five indicated degrees as columns,
the resulting matrix is
\[
 \left(\begin{smallmatrix}
 1&0&0&0&0\\1&1&0&0&0\\0&0&1&0&0\\0&0&1&1&0\\0&0&0&1&1
 \end{smallmatrix}\right).
\]
The geometric comparison gives an additive logarithm on \(G\)
with the required local integrals. Its span \(W\) therefore has
dimension at most four. Four principal divisor relations give a
linear system of determinant \(539\), invertible modulo \(16\).
The integral computation solves this system modulo \(16\).
Dividing the first three rows by two and the last by four gives
the integral vectors in~\eqref{rows}.
\end{proof}
\files{The rank input is \code{target_rank_bounds} in \code{integration/Targets.lean}.
See \code{GraphRank.lean}, \code{Table15.lean}, \code{Units.lean},
\code{Spans.lean} and \code{Basis.lean} in the rank project's \code{TwoCurves/}.}

\newpage
\section{Excluding an extra point in each disk}\label{s:disk}
In~\eqref{rows} the minor on columns \(0,2,3,6\), numbered from zero,
is odd. Hence these vectors span \(W\), and solving in these four
coordinates shows that every \(v\in\Lambda\) has integral coefficients
in this basis. Reading the rows modulo two and modulo four gives
\begin{equation}\label{test}
 v_1\equiv v_5\equiv0\pmod2,\qquad
 2v_0+3v_2+v_3+v_4\equiv0\pmod4 .
\end{equation}
This saturation takes place in the vector space. The rational divisor
classes themselves need not generate the group.

\begin{prop}\label{fifteen}
There is no extra solution at \(15\).
\end{prop}
\begin{proof}
If \(x\in\Z_2\), then \(y\in\Z_2\). Replace \(y\) by \(1-y\) if
necessary to make it even. Choose \(a_0=0\) for even \(x\), and take
\(a_0\in\{1,-1\}\) congruent to \(x\) modulo four for odd \(x\).
If \(s=x-a_0\ne0\), divide the integral from \((a_0,0)\) by \(s\).
The vector in \(W\) so obtained is
\[
 v=\frac1s\int_0^s
 \frac{\big((a_0+t)^i\big)_{0\le i\le6}}{\sqrt{1+4f(a_0+t)}}\,dt
 =\sum_{j\ge0}w_j\frac{s^j}{j+1}.
\]
The \(w_j\) are integral by the binomial expansion. Since
\(j-\nu_2(j+1)\ge1\) for \(j\ge2\), \(v\in\Lambda\).
For odd \(x\), \(v\equiv(1,\ldots,1)\pmod2\), contradicting~\eqref{test}.
At zero, \(w_0=e_0,\ w_1=2e_0+e_1\), where \(e_i\) denotes a coordinate
vector. If \(x\equiv2\pmod4\), then \(v_1\) is odd. If \(x=4r\),
then \(v\equiv e_0+2r e_1\bmod4\). The last expression
in~\eqref{test} is now \(2\bmod4\), a contradiction.

Suppose instead that \(\nu_2(x)<0\). Then \(2\nu_2(y)=15\nu_2(x)\),
so \(\nu_2(x)\le-2\). Since
\((2y-1)^2=4x^{15}(1-x^{-14}+x^{-15}/4)\) and the parenthesis is
in \(1+8\Z_2\), \(x\) is a square in \(\Q_2\).
Write \(x=t^{-2}\) with \(t\in2\Z_2\), choosing the sign for which the
primitives at infinity satisfy
\[
 A_i(0)=0,\qquad A_i'(t)=t^{12-2i}(1-t^{28}+t^{30}/4)^{-1/2}.
\]
The parameters \(0,2,-2\) account for infinity and the pair over \(1/4\).
For any other \(t\), the vector
\[
 v=\frac{A(t)/t-A(2)/2}{t^2-4}
\]
lies in \(W\) by Lemma~\ref{log}. The series \(A_i(t)/t\) are even.
In the constant term of the binomial expansion of the radical's
reciprocal, the divided difference leaves \(e_5/3\) modulo two.
Indeed the degree-zero term cancels and terms of degree at least four
give multiples of four. At binomial index \(k\ge1\) a term of degree
\(d=12-2i+28k+2j\), \(0\le j\le k\), has coefficient of valuation
at least \(-2k-2j\), since \(d+1\) is odd. The geometric sum
\((t^d-2^d)/(t^2-4)\) has valuation at least \(d-2\). The resulting
bound \(26k-2\) tends to infinity. Thus \(v\in\Lambda\) with
\(v_5\) odd, again impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm}]
Propositions~\ref{grid}, \ref{sixteen} and \ref{fifteen} exhaust the
range. Substitution at the four remaining abscissae gives the table.
Only the pair over \(1/4\) is nonintegral.
\end{proof}
\newpage
\section{The formal proof and its dependencies}\label{s:verification}
Two Lean developments prove the two ranges of Theorem~\ref{thm}.
Their conclusions combine by the case distinction \(n=15\) or \(n\ge16\). The following names are in
the namespace \code{TwoCurves}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Range and Lean version&Classification&Count\\
\midrule
\(n=15\), 4.36.0&\code{Direct15.rational}&\code{Direct15.eight}\\
\(n\ge16\), 4.34.1&\code{rational_classification_16}&\code{eight_from_16}\\
\bottomrule
\end{tabular}
\end{center}
The first pair is in \code{Family/Direct15.lean}. Its proof of the
abscissa restriction starts with the rank bound and the comparison of
integrals, then applies \code{span15} and \code{Disks.exclude15}.
The proof traversal in \code{DirectChecks15.lean} checks that the
earlier classification in the rank development is absent from the
dependencies of the counts. The second pair is in
\code{Family/FanResult.lean}. In both ranges the classification is an
equivalence and the count concerns the set of ordered rational pairs.

\subsection{Finite verification}
The grid tests encode sets of residues as bits. In a row of height bound
\(B\) the index \(B+a\) accounts for a signed numerator \(a\). For the
test of Section~\ref{s:fan}, the bit index is instead the complementary
factor \(\ell\). In both implementations, the proof first establishes
that the bit for a genuine extra point survives each filter. Kernel
reduction then verifies the finite tables and the rejection of the
remaining candidates. For example, \code{GridNineteen.lean} checks the
equality of its precomputed table with the defining function and applies
it to the square denominators. The external count of \(187\,100\)
triples \((k,j,m)\) at \(16\) is a diagnostic only.

\subsection{A single statement}
The \href{https://github.com/xangma/lean-preprints/tree/0718b291aa110ec537df839bda8806de43ab2357/eight-affine-points}{Lean sources} include \code{FifteenResult.lean}, with
\code{rational_classification_15} and \code{eight_from_15} on Lean
4.34.1. An auxiliary exclusion over natural numbers connects the two
environments. The proof terms for the rank-based exclusion and its
conversion are checked in the receiving kernel. This avoids identifying
two versions of the rational number type. The combined classification
was checked incrementally from the saved transfers. The reproduction
notes distinguish that check from the independent builds and identify
the exact sources. The axiom reports for the displayed classifications
and counts contain only \code{propext}, \code{Classical.choice} and
\code{Quot.sound}.

\smallskip
\noindent{\small\textbf{Provenance.} GPT-6.3 Astra and other OpenAI models worked on the arguments, Lean proofs and text. Checks used Lean, leanchecker and Python. Xan Morice-Atkinson prompted the models and coordinated the work. No part has been checked and understood by a human.\par}

\begingroup\small
\renewcommand{\refname}{References and formal libraries}

\endgroup
\end{document}